\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm]{geometry}
\usepackage{booktabs,microtype,xcolor}
\usepackage[hyphens]{url}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
 urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Negative Stringy Hodge Numbers and Pure Cohomology of Partial Complements},
 pdfauthor={Taejun Kim}}
\newtheorem{mainthm}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\theoremstyle{remark}

\newcommand{\PP}{\mathbf P}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\CC}{\mathbf C}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\Est}{E_{\mathrm{st}}}
\newcommand{\Hst}{H_{\mathrm{st}}}
\newcommand{\hst}{h_{\mathrm{st}}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\Tot}{\operatorname{Tot}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\odd}{r_{\mathrm{odd}}}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\OO}{\mathcal O}

\title{Negative Stringy Hodge Numbers and\\
Pure Cohomology of Partial Complements}
\author{Taejun Kim}
\date{12 December 2026}

\begin{document}
\maketitle
\begin{abstract}
We construct a projective Gorenstein terminal twelvefold $X$ with
polynomial stringy $E$-function and $\hst^{6,6}(X)=-6$.
On a projective log resolution that is an isomorphism over the smooth
locus, deleting any subset of the exceptional divisors leaves a variety
with pure ordinary rational cohomology. Thus all positive depths of the
corresponding Gysin rows have zero homology. Clearing the discrepancy
denominators gives a polynomial with nonnegative coefficients after the
Hodge sign change. Successive blowups over one singular point of $X$ yield
partial complements whose depth-one Gysin homology has arbitrarily large
dimension in a fixed weight.
\end{abstract}

\begin{small}
\end{small}

\section{Introduction}

Can a stringy Hodge number be negative when the smooth locus has pure
cohomology? We give an example where purity holds on a whole family of
open sets on a resolution. A sequence of resolutions then shows how
these open sets can change while the smooth locus stays fixed.

We work over $\CC$. For a normal projective variety $X$ with Gorenstein
canonical singularities, write $\Hst(X;u,v)=\Est(X;-u,-v)$ for the
stringy $E$-function with the Hodge sign change. When $\Est$ is
polynomial, $\hst^{p,q}(X)=[u^pv^q]\Hst(X;u,v)$. Set $t=uv$ and
$[m]_t=1+t+\cdots+t^{m-1}$ for $m\ge1$.
A resolution $f:Y\to X$ is \emph{admissible} here if it is projective
and birational, $Y$ is smooth, $f$ is an isomorphism over $X_{\reg}$,
and its entire exceptional locus is a simple normal crossings divisor.
Cohomology is ordinary with rational coefficients unless otherwise stated.

\begin{mainthm}\label{thm:pure}
There is a normal projective Gorenstein terminal Fano twelvefold $X$
of Picard number one with
\[
 \Hst(X;u,v)=([7]_t+9t^3)(1+t^2-t^3+t^4+t^6),
 \qquad \hst^{6,6}(X)=-6.
\]
It has an admissible resolution $f_0:Y\to X$ with two exceptional
divisors $E_0,E_1$ of discrepancies $1,4$. For all
$S\subseteq\{0,1\}$ and $k$, $H^k(Y\setminus\bigcup_{i\in S} E_i)$
is pure of weight~$k$.
\end{mainthm}

Batyrev conjectured nonnegativity for polynomial stringy $E$-functions
\cite[Conjecture~3.10]{Bat98}. Satriano and Usatine found a sevenfold
counterexample \cite[Theorem~1.2]{SU26}. Huang and Satriano classified
the bidegrees of universal nonnegativity and established the dimension
threshold of five for counterexamples \cite[Theorems~B and~C]{HS26}.
In particular their examples already allow negativity at $(6,6)$
in dimension twelve. Dais extended the hypersurface construction of
\cite[Theorem~6.1]{HS26} and related the negative terms to primitive
middle cohomology \cite[Theorems~3.2 and~4.4]{Dais26}.
In Section~\ref{sec:comparison} we show that the indicated earlier
counterexamples have an obstruction to purity on the smooth locus itself.

For an admissible resolution write $D_i$ for its exceptional primes,
$a_i$ for their discrepancies and $I_+=\{i:a_i>0\}$.
A \emph{partial complement} is $U_S=Y\setminus\bigcup_{i\in S}D_i$,
where $S\subseteq I_+$. The piece $\Gr_{k+p}^W H^k(U_S)$ has
\emph{depth} $p$. It is the homology at depth $p$ of the weight-$(k+p)$
Gysin row. We will use
\begin{equation}\label{eq:rank}
 \odd(U)=\sum_{k}\sum_{\substack{p>0\\p\ {\rm odd}}}
       \dim_{\QQ}\Gr_{k+p}^W H^k(U),\qquad
 R_-(f)=\sum_{S\subseteq I_+}\Bigl(\prod_{i\in S}a_i\Bigr)\odd(U_S).
\end{equation}
The multiplicities arise on clearing the formal discrepancy denominator
$\prod_i[a_i+1]_t$. Each odd depth contributes with negative sign to
that product times $\Hst(X)$, as we show in
Proposition~\ref{prop:parity}. In Theorem~\ref{thm:pure} the product
has nonnegative coefficients. Division introduces a negative coefficient.

\begin{mainthm}\label{thm:change}
Start with the resolution $f_0$ constructed in Section~\ref{sec:construction}
for Theorem~\ref{thm:pure}. Blow up $E_0\cap E_1$
and then, at each step, the intersection of the strict transform of
$E_0$ with the newest exceptional divisor. The resulting resolutions
$f_N:Y_N\to X$ after $N$ blowups are admissible. All centers lie over
one singular point. For each $N\ge1$ there exists a subset $S_N$ with
\[
 \dim_{\QQ}\Gr_{24}^W H^{23}(U_{S_N})=\lceil N/2\rceil .
\]
Moreover,
\[
 R_-(f_0)=0,\qquad R_-(f_1)=56,\qquad R_-(f_2)=1356,\qquad
 R_-(f_N)\ge 56\prod_{j=2}^N(4+2j)\quad(N\ge2).
\]
\end{mainthm}

The first assertion about cohomology counts one weight on one open set,
before any multiplicities. The much faster lower bound for $R_-$ uses
the multiplicities in~\eqref{eq:rank}. Throughout the construction the
complement of the full exceptional divisor is $X_{\reg}$.

\section{Partial complements and the discrepancy factors}

Write $D_J=\bigcap_{i\in J}D_i$, $D_\varnothing=Y$, and
$D_J^\circ=D_J\setminus\bigcup_{i\notin J}D_i$ for $J\subseteq I$,
where $I$ indexes all exceptional primes. We include every connected
component of $D_J$. Choose compatible canonical divisors so that
$K_Y=f^*K_X+\sum_i a_i D_i$, with $a_i\in\ZZ_{\ge0}$.
Write $E_c$ for the Hodge--Deligne polynomial with compact support,
and $E_{\ord}$ for its ordinary cohomology analogue. Thus
\[
 E_{\ord}(U;u,v)=\sum_{k,r,s}(-1)^k
 h^{r,s}(\Gr_{r+s}^W H^k(U))u^rv^s ,
\]
and $E_c$ uses $H_c^k$ in place of $H^k$. For smooth projective $V$
we write $E(V)$ for either polynomial and $H(V)=E(V;-u,-v)$.
Batyrev's formula and inclusion--exclusion give
\begin{equation}\label{eq:bat}
\begin{aligned}
 \Est(X;u,v)&=\sum_{J\subseteq I} E_c(D_J^\circ;u,v)
         \prod_{i\in J}[a_i+1]_t^{-1},\\
 \Hst(X;u,v)&=\sum_{J\subseteq I_+}H(D_J)
         \prod_{i\in J}\bigl([a_i+1]_t^{-1}-1\bigr).
\end{aligned}
\end{equation}
The first expression is independent of the resolution
\cite[Definition~3.1 and Theorem~3.4]{Bat98}. In the second,
a crepant component has factor zero. It stays in $Y$ and is never
selected for deletion.

\subsection{The Gysin row}

Olano \cite[Remark~1.7, (1.8) and \S6]{Ola21} and Huang and Satriano
\cite[Proposition~3.7]{HS26} use the full complement in low bidegrees.
For each $S\subseteq I_+$ consider Deligne's weight spectral sequence
\cite[\S3.2]{Del71}
\[
 K_{S,q}^{-p}:=E_1^{-p,q}(U_S)
 =\bigoplus_{\substack{J\subseteq S\\|J|=p}}H^{q-2p}(D_J)(-p)
 \ \Longrightarrow\ H^{q-p}(U_S).
\]
Here $p\ge0$ and the Tate twist $(-p)$ raises weight by $2p$.
Order the components. The differential $d_p$ out of depth $p$
is the alternating sum of Gysin pushforwards, with sign $(-1)^{j-1}$
when deleting the $j$-th index, starting at $j=1$.
The terms of the row are pure of weight $q$ since the strata $D_J$
are smooth projective. The differentials beyond the first therefore
vanish by weight \cite[Corollaire~3.2.13]{Del71}, giving
\begin{equation}\label{eq:row}
 H^{-p}(K_{S,q})=\ker d_p/\im d_{p+1}
 \simeq\Gr_q^W H^{q-p}(U_S).
\end{equation}
In particular depth one is computed modulo the incoming image from
depth two. The Euler characteristic of the same spectral sequence gives
\begin{equation}\label{eq:ord}
 E_{\ord}(U_S;-u,-v)=\sum_{J\subseteq S}(-t)^{|J|}H(D_J).
\end{equation}
The power of $t$ comes from the twist and the sign from the depth.

\subsection{Clearing the denominator}

For $b=(b_i)_{i\in I}$ with integers $0\le b_i\le a_i$ set
$B_b=\sum_i b_i$ and $S_b=\{i:b_i<a_i\}$. In particular $S_0=I_+$.
Let $Q_f(t)=\prod_{i\in I}[a_i+1]_t$, before any cancellation.

\begin{proposition}\label{prop:parity}
We have the polynomial identity
\begin{equation}\label{eq:cleared}
 Q_f(t)\Hst(X;u,v)=\sum_b t^{B_b} E_{\ord}(U_{S_b};-u,-v).
\end{equation}
At bidegree $(r,s)$, put $w=r+s$. Its coefficient is
\[
 \sum_b\sum_{p\ge0}(-1)^p
 h^{r,s}\!\left(H^{-p}(K_{S_b,w-2B_b})(-B_b)\right).
\]
Summing $\dim_{\QQ}H^{-p}(K_{S_b,w-2B_b})$ over $b$, $w$ and odd
$p>0$ gives exactly $R_-(f)$.
\end{proposition}
\begin{proof}
Inserting~\eqref{eq:ord} in the right side of~\eqref{eq:cleared}
gives the multiplier of $H(D_J)$ for $J\subseteq I_+$ as
\[
 \prod_{i\notin J}[a_i+1]_t
 \prod_{i\in J}(-t[a_i]_t)
 = Q_f(t)\prod_{i\in J}\bigl([a_i+1]_t^{-1}-1\bigr).
\]
This proves the identity by~\eqref{eq:bat}.
The factor $t^{B_b}$ shifts both Hodge indices by $B_b$. A class
in degree $k$ and weight $q$ before the twist is counted in degree
$k+2B_b$ and weight $w=q+2B_b$, so its sign is
$(-1)^{k+2B_b+w}=(-1)^{q-k}$. Now apply~\eqref{eq:row}.
There are $a_i$ choices of $b_i$ for a selected component and one
choice otherwise. Grouping by $S_b$ gives precisely the sum in~\eqref{eq:rank}.
\end{proof}

Thus $R_-(f)=0$ suffices for coefficientwise nonnegativity of the
cleared polynomial. Purity of all $U_S$ gives the stronger conclusion
that every positive depth vanishes, including even depths.

\subsection{Comparison with earlier counterexamples}\label{sec:comparison}

For terminal $T$ all exceptional discrepancies are positive. On any admissible
resolution the full complement is $T_{\reg}$, so
$R_-(f)\ge\odd(T_{\reg})$. We record two ways to detect a positive
right side. In both, $T$ is normal projective Gorenstein terminal.

\begin{proposition}\label{prop:compare}
\leavevmode
\begin{enumerate}
\item If a coefficient of $\Hst(T)$ at the origin is negative in a
bidegree $(r,s)$ with $\min(r,s)\le2$, then $\odd(T_{\reg})>0$.
\item Suppose $T$ admits an admissible resolution with a single exceptional
prime of discrepancy one. Let $P=T\times(\PP^1)^n\times W$, with
$n\ge1$ and $W$ smooth connected projective. If $\Hst(P)$ has a negative
coefficient, then $\odd(P_{\reg})>0$.
\end{enumerate}
\end{proposition}
\begin{proof}
For $a\ge1$ one has $[a+1]_t^{-1}-1=-t+\mathbf1_{a=1}t^2+O(t^3)$.
In a product of two or more such factors the correction to the product
of the leading terms starts in degree at least three in $t$.
Consequently~\eqref{eq:bat} and~\eqref{eq:ord} give
\[
 \Hst(T)\equiv E_{\ord}(T_{\reg};-u,-v)
       +t^2\sum_{a_i=1}H(D_i)\pmod{(uv)^3}
 \quad\text{in }\ZZ[[u,v]] .
\]
A multiple of $(uv)^3$ has no term with $\min(r,s)\le2$. The correction is nonnegative, and a negative coefficient
of the ordinary term requires odd depth by~\eqref{eq:row}.

For the second assertion, write $Y_T$ for the given resolution space.
Using its product with the identity in~\eqref{eq:bat} gives
\[
 \Hst(P)=\big((1+t)\Hst(T)\big)(1+t)^{n-1}H(W),\qquad
 (1+t)\Hst(T)= E_{\ord}(T_{\reg};-u,-v)+tH(Y_T),
\]
where the latter identity is~\eqref{eq:cleared}. All factors outside
the parentheses in the first identity are nonnegative. Hence the
ordinary term in the second has a negative coefficient. This argument
does not require polynomiality of $\Hst(T)$. Since
$P_{\reg}=T_{\reg}\times(\PP^1)^n\times W$, K\"unneth and purity of
the smooth projective factors preserve the nonzero odd depth.
\end{proof}

The sevenfold in \cite[Theorem~1.2]{SU26} is Gorenstein terminal
and has $\hst^{2,5}=-1$, so Proposition~\ref{prop:compare}(1) applies.
For the negative products of \cite[Theorem~1.3]{Dais26}, take
$T=Y_{m,d}$ and $W$ a point in part~(2). The blowup of its linear
singular locus has one smooth exceptional prime of discrepancy one
\cite[Theorem~3.2]{Dais26}. The same hypotheses hold for the
singular cubic fourfold used in \cite[Theorem~6.1 and \S6.2]{HS26}.
There is at least one $\PP^1$ factor, and the additional smooth curve
factors in the proof of their Theorem~B can be included in $W$.
Taking products with smooth varieties preserves terminality, as is
seen on the product resolution. Thus every admissible resolution of
each of these counterexamples has positive $R_-$.

\section{A twelvefold with pure partial complements}\label{sec:construction}

The projective cone in \cite[Example~5.1]{Bat98} has a smooth Fano
base. We first form a join and then take a cone over its fifth Veronese
embedding. The intermediate base is singular. We compute the two
discrepancies directly.

\subsection{The intersection of quadrics}

Let $Z=V(Q_1,Q_2)\subset\PP^8$, where
\[
 Q_1=\sum_{j=0}^8 x_j^2,\qquad Q_2=\sum_{j=0}^8 jx_j^2 .
\]
A dependence of the two gradients would force
$(\lambda+j\mu)x_j=0$ for every $j$ and some $[\lambda:\mu]\in\PP^1$.
At most one coordinate could be nonzero, contradicting $Q_1=0$.
Thus $Z$ is a smooth complete intersection of dimension six. It is
connected by weak Lefschetz. Put $h=c_1(\OO_Z(1))$, so $K_Z=-5h$.

\begin{lemma}\label{lem:ci22-hodge}
The cohomology of $Z$ is pure Tate, with Hodge--Deligne polynomial
\begin{equation}\label{eq:ci22-hodge}
 E(Z;u,v)=H(Z;u,v)=[7]_t+9t^3,
\end{equation}
and $\dim_{\QQ}H^6_{\mathrm{prim}}(Z;\QQ)=9$.
\end{lemma}
\begin{proof}
Consider the pencil incidence variety
$\mathcal I=\{([x],[\lambda:\mu])\in\PP^8\times\PP^1:\lambda Q_1(x)+\mu Q_2(x)=0\}$,
which is the blowup of $\PP^8$ along $Z$. Hence
$E(\mathcal I)=E(\PP^8)+tE(Z)=[9]_t+tE(Z)$. Projecting
$\mathcal I\to\PP^1$, the fibre over each of the nine singular values
$[\lambda:\mu]=[-j:1]$ ($0\le j\le 8$) is a projective cone over a smooth
six-dimensional quadric $Q^6$ (of polynomial $[7]_t+t^3$), so each
singular fibre has class $1+t([7]_t+t^3)=[8]_t+t^4$. Over
$\PP^1\setminus\{9\text{ points}\}$, every fibre is a smooth
seven-dimensional quadric $Q^7$ whose cohomology is generated by the
powers of the relative hyperplane class. These global classes trivialize
the local systems of the projection to the open base, so the compactly supported Leray
spectral sequence gives $(t+1-9)[8]_t$ over the open base. Summing open
and singular strata gives
\[
 [9]_t+tE(Z)=(t-8)[8]_t+9([8]_t+t^4)=[2]_t[8]_t+9t^4.
\]
Since $[2]_t[8]_t-[9]_t=t[7]_t$, dividing by $t$ yields
$E(Z)=[7]_t+9t^3$. Because $Z$ is smooth and projective of dimension six
and $E(Z)$ is a polynomial in $t=uv$, every cohomology group $H^{2k}(Z)$
is pure of type $(k,k)$ and $H^{2k+1}(Z)=0$, with
$\dim H^6_{\mathrm{prim}}(Z)=10-1=9$.
\end{proof}

\subsection{The two contractions}

Give all variables degree one in
\[
 R=\CC[x_0,\ldots,x_8,y_1,\ldots,y_5]/(Q_1,Q_2),\qquad
 B=\Proj R,\quad S=R^{(5)},\quad X=\Proj(S[w]).
\]
Here $S_j=R_{5j}$ and $\deg w=1$.
The join $B\subset\PP^{13}$ of $Z$ with
$\Lambda=\{x_0=\cdots=x_8=0\}\simeq\PP^4$ has dimension eleven.
The cone $X$ over $(B,\OO_B(5))$ has dimension twelve.

\paragraph{The canonical sheaf.}
The ring $R$ is a complete intersection of dimension twelve, with
$\omega_R=R(-10)$. The gradient calculation gives the singular locus
of $\Spec R$ as the linear space $x=0$, of codimension seven.
Serre's criterion gives normality. The cone is connected, hence
$R$ is a domain. The scalar $\mu_5$-invariants form $S$, a normal
domain generated by $S_1$. Passing to degrees divisible by five in
local cohomology and in the canonical module
\cite[Theorem~3.1.1 and Corollary~3.1.3]{GW78} gives
\[
 S\ \text{is Cohen--Macaulay},\qquad
 (\omega_S)_j=(\omega_R)_{5j}=R_{5j-10}=S_{j-2}.
\]
These identifications respect the graded module structure. Thus
$\omega_{S[w]}=S[w](-3)$. In particular $X$ is normal and
Gorenstein with $\omega_X=\OO_X(-3)$. As $S[w]$ is generated in
degree one, $\OO_X(1)$ is very ample and $X$ is Fano.

\paragraph{The resolution.}
We use projective bundles of lines, with tautological subbundle
$\OO(-1)$. Define
\[
 \widetilde B=\PP_Z(\OO_Z(-1)\oplus\OO_Z^{\oplus5}),\quad
 \xi=c_1(\OO_{\widetilde B}(1)),\qquad
 Y=\PP_{\widetilde B}(\OO\oplus\OO(-5\xi)),\quad
 \eta=c_1(\OO_Y(1)).
\]
Write $\pi:Y\to\widetilde B$ and suppress pullbacks of divisor classes.
The inclusion $\OO_Z(-1)\subset\OO_Z^{\oplus9}$ together with the
five trivial summands defines $g:\widetilde B\to B$ pulling the
hyperplane class back to $\xi$. Off $\Lambda$, the $x$-coordinates
recover the point of $Z$, giving the inverse. Over $\Lambda$ the
divisor
\[
 F=\PP_Z(\OO_Z^{\oplus5})=Z\times\PP^4
\]
maps by projection to $\PP^4$. The map from the tautological line
to $\OO_Z(-1)$ cuts out $F$, so $[F]=\xi-h$.

The analogous tautological map for the embedding by $\OO_B(5)$ sends
$\PP_B(\OO\oplus\OO_B(-5))$ onto $X$. It contracts the trivial
summand section to the vertex $v$ and identifies its complement
with $\Tot(\OO_B(5))$. A line projecting nontrivially to $\OO_B(-5)$
is the graph of a linear map from this line bundle to $\OO$.
Pulling the bundle back by $g$ gives a projective birational
$f_0:Y\to X$ with $f_0^*\OO_X(1)=\OO_Y(1)$. Its two exceptional primes
and their classes are
\[
 E_0=\PP_{\widetilde B}(\OO),\quad [E_0]=\eta-5\xi,\qquad
 E_1=\pi^{-1}(F),\quad [E_1]=\xi-h.
\]
Indeed the projection of the tautological line to $\OO(-5\xi)$
cuts out $E_0$. The section and the inverse image of $F$ are smooth
and transverse along $C=E_0\cap E_1\simeq F$, with $f_0(C)=\{v\}$.
On $E_1\setminus C$ the map has fibers isomorphic to $Z$ over
the line bundle restricted to $\Lambda$. Outside $E_0\cup E_1$
both maps are isomorphisms.

The singular locus of $B$ is $\Lambda$ by the same Jacobian test.
Away from $v$ the singular locus of $X$ is therefore its inverse
image in the total space of the line bundle. In the chart $w\ne0$,
the vertex is the origin of $\Spec S$. Its tangent space has dimension
$\dim S_1=\binom{18}{5}-2\binom{16}{3}+14=7462>12$ by the complete
intersection Hilbert series. Hence $f_0$ is admissible.

\paragraph{Discrepancies and Picard group.}
For a rank-$r$ bundle $V$, the relative canonical class in our
convention is $-r c_1(\OO(1))-c_1(V)$. Thus
\[
 \begin{aligned}
 K_{\widetilde B}&=-6\xi-4h=-10\xi+4[F],\\
 K_Y&=-2\eta+5\xi+\pi^*K_{\widetilde B}
      =-3\eta+(\eta-5\xi)+4[E_1].
 \end{aligned}
\]
This calculation gives linear equivalence. For compatible canonical
divisors the difference $K_Y-f_0^*K_X-E_0-4E_1$ is an exceptional
principal divisor. Its defining rational function has no divisorial
zeros or poles on the normal projective target and is constant. Thus
\begin{equation}\label{eq:disc}
 K_Y=f_0^*K_X+E_0+4E_1 .
\end{equation}
Both discrepancies are positive. Any further divisor exceptional over
the smooth $Y$ has positive discrepancy there, to which pullback
of the effective $E_0+4E_1$ adds a nonnegative order. This proves
terminality.

For $M\in\Pic(X)$ write $f_0^*M=\pi^*L\otimes\OO_Y(a)$. Restriction
to $E_0\simeq\widetilde B$ makes both $f_0^*M$ and $\OO_Y(1)$
trivial, so $L$ is trivial. Since $f_{0*}\OO_Y=\OO_X$ by normality,
the projection formula gives $M=\OO_X(a)$. Hence $X$ has Picard
number one.

\subsection{The polynomial and the four open sets}

\begin{proof}[Proof of Theorem~\ref{thm:pure}]
The preceding construction gives the required geometry. Put
$U=\widetilde B\setminus F=\Tot(\OO_Z(1)^{\oplus5})$, using the
graph description again. In the order
$Y\setminus(E_0\cup E_1), E_0\setminus C, E_1\setminus C, C$,
the compactly supported polynomials are $E(Z)$ times
$t^6,t^5,t[5]_t,[5]_t$. Indeed the first and third strata are line
bundles over $U$ and $F$, respectively, and the second is $U$.
By~\eqref{eq:bat}, \eqref{eq:disc} and Lemma~\ref{lem:ci22-hodge},
\[
 \begin{aligned}
 \Est(X)&=E(Z)\left(t^6+\frac{t^5}{[2]_t}
              +\frac{t[5]_t}{[5]_t}+\frac{[5]_t}{[2]_t[5]_t}\right)\\
 &=E(Z)(1+t^5)\frac{[3]_t}{[2]_t}
   =([7]_t+9t^3)(1+t^2-t^3+t^4+t^6).
 \end{aligned}
\]
This polynomial is unchanged by the Hodge sign change. Its central
coefficient is $1+1-10+1+1=-6$.

For ordinary cohomology the four partial complements are as follows.
\[
 \begin{array}{c|l|l}
 S& U_S & H^k(U_S)\\ \hline
 \varnothing & Y & H^k(Y)\\
 \{0\}& \Tot(\OO_{\widetilde B}(5\xi)) & H^k(\widetilde B)\\
 \{1\}& \pi^{-1}(U)& H^k(Z)\oplus H^{k-2}(Z)(-1)\\
 \{0,1\}& \Tot(\OO_{\widetilde B}(5\xi)|_U)& H^k(Z)
 \end{array}
\]
The vector bundle identifications follow by pullback and the zero
section. For $\pi^{-1}(U)$ use the projective bundle formula with
$\eta$. All these maps respect mixed Hodge structures, so every entry
is pure of weight $k$. This proves the theorem.
\end{proof}

It follows that $R_-(f_0)=0$. The four supports in the table have
multiplicities $1,1,4,4$, so~\eqref{eq:cleared} accounts for all ten
tuples. The full denominator is $[2]_t[5]_t$, even though $[5]_t$
already cancels in the calculation. In the cleared polynomial the
coefficient of $t^6$ is $45$. The lower coefficients of $\Hst(X)$
contribute $2(11+2+10+2)+1=51$, leaving $45-51=-6$ on division.

\section{Changing the resolution of the fixed twelvefold}

\subsection{The chain and its top weight}

Set $Y_0=Y$, and blow up $C$ to obtain $Y_1$ with exceptional divisor
$G_1$. Denote strict transforms on $Y_N$ by a superscript $(N)$,
omitting it when the model is clear. For $N\ge2$ blow up
$E_0^{(N-1)}\cap G_{N-1}$ to obtain $Y_N$ and the new divisor $G_N$.
Write $f_N$ for the composite to $X$.

Blowing up the intersection of two transverse components replaces it
by the projectivization of the sum of their two normal lines restricted
to the intersection. The strict transforms are disjoint and meet the
new divisor along the two disjoint sections given by the summands.
Indeed, in parameters $x,y$ defining the components the two charts
have coordinates $(x,y/x)$ and $(x/y,y)$ transverse to the center.
The blowup on either component is along a Cartier divisor and hence is
an isomorphism there. Inductively the complete exceptional divisor is
simple normal crossings with graph
\[
 E_0^{(N)}\;{-}\;G_N\;{-}\;\cdots\;{-}\;G_1^{(N)}
      \;{-}\;E_1^{(N)}
\]
with the $N$ interior vertices in decreasing order of their indices.
Each edge represents a copy of $C$, identified with it by projection
along the successive centers. There are no triple intersections. All new centers
map to $v$, so each $f_N$ is admissible. A codimension-two blowup
adds one to the sum of the two discrepancies through the center.
Thus $a_{G_1}=1+1+4=6$ and $a_{G_j}=a_{G_{j-1}}+2=4+2j$
for $j\ge2$. The endpoint discrepancies remain $1,4$.

\begin{lemma}\label{lem:top}
Let $\Gamma$ be the graph of this chain and $\Gamma[S]$ the induced
subgraph on a nonempty subset $S$ of its vertices. Then
\[
 \dim\Gr_{24}^W H^{23}(U_S)=b_0(\Gamma[S])-1 .
\]
\end{lemma}
\begin{proof}
The unshifted row $K_{S,24}$ consists of the top cohomology of
the selected intersections, the selected divisors and $Y_N$,
in that order. Each individual stratum is connected and contributes a copy of
$\QQ(-12)$ after twisting. With point classes of trace one as bases,
each Gysin pushforward preserves trace. Thus the first differential
is the oriented incidence matrix, and the second sums the vertex
coordinates. The former has rank $|S|-b_0(\Gamma[S])$ and the latter
has rank one. Apply~\eqref{eq:row}.
\end{proof}

Selecting alternate vertices starting at the left endpoint gives
$\lceil(N+2)/2\rceil$ isolated vertices. This proves the asserted
dimension $\lceil N/2\rceil$ without counting any copies. Weight
$24$ here is intrinsic to the open set. Its contribution to the
$b$-summand of~\eqref{eq:cleared} occurs at weight $24+2B_b$.
On $Y_0$ with both vertices selected the same row is
$\QQ\to\QQ^2\to\QQ$ up to twist. The outgoing kernel has dimension
one and is entirely the incoming image.

\subsection{A description by edge classes}

We now compute the aggregate over all weights for $N=1,2$. Set
$\ell=\xi|_C$, the hyperplane class of $\PP^4$ in $C=Z\times\PP^4$.
By the geometry of Section~\ref{sec:construction} the two normal
line bundles $L_i=N_{E_i/Y}|_C$ have first Chern classes
\begin{equation}\label{eq:normal}
 n_0=-5\ell,\qquad n_1=\ell-h .
\end{equation}

\begin{lemma}\label{lem:edges}
Fix weight $q$ and orient the chain from left to right. Assign one
class in $V_q=H^{q-4}(C)(-2)$ to each edge. The space $H^{-1}(K_{S,q})$
is isomorphic to the space of assignments satisfying the following rules.
\begin{enumerate}
\item Set the parameter of each edge with both endpoints in $S$ to zero.
An omitted endpoint of the chain also forces its adjacent parameter
to be zero.
\item At an omitted interior vertex, the two adjacent parameters
are equal. Their common value is killed by cup product with the
difference of the two section classes, viewed on $C$.
\end{enumerate}
There are no further conditions.
\end{lemma}
\begin{proof}
The full complement is $X_{\reg}$, pure by Theorem~\ref{thm:pure}.
There is no depth three. By~\eqref{eq:row} the full $d_2$ is injective
and maps onto $\ker d_1$. A depth-one cycle for $S$ extends by zero
to a full cycle and so has a unique lift to edge classes. Conversely
a lift defines a cycle for $S$ precisely when its boundary vanishes
at the omitted vertices. Passing to homology quotients by all edge
classes internal to $S$, which are free coordinates in these conditions.
This justifies setting them to zero.

At the left endpoint the restriction $H^*(E_0)\to H^*(C)$ is
surjective since the pullbacks from $Z$ and $\xi|_C=\ell$ generate
$H^*(C)$. At the right endpoint $C$ is a section of $E_1\to F$
and restriction splits by pullback. The corresponding Gysin maps
are injective by Poincar\'e duality. These facts persist under the
Cartier blowup isomorphisms above.

An interior vertex is a ruled variety $\PP_C(L\oplus M)$, with
projection $\rho$ and $\zeta=c_1(\OO(1))$. Its two section classes
are $\zeta+\rho^*c_1(L)$ and $\zeta+\rho^*c_1(M)$, since each
section is cut out by projecting the tautological line to the
other summand. Later blowups leave this description of the two
sections unchanged under the isomorphism on that vertex.
By the projection formula the signed boundary there is
\[
 (\zeta+\rho^*c_1(L))\rho^*x
       -(\zeta+\rho^*c_1(M))\rho^*y
\]
after naming the sections in order. Comparing the two projective
bundle coefficients gives $x=y$ and $(c_1(L)-c_1(M))x=0$.
\end{proof}

\subsection{The first two blowups}

\begin{proposition}\label{prop:jumps}
The ranks on the first and second blowups are $56$ and $1356$,
respectively.
\end{proposition}
\begin{proof}
On $Y_1$ only the subset consisting of both endpoints can contribute.
By Lemma~\ref{lem:edges}, a selected middle vertex leaves no parameter.
If it is omitted, the two parameters agree, so omitting either endpoint
kills both.
Omitting the middle vertex between two selected endpoints leaves
one parameter in
\[
 \ker\bigl((h-6\ell)\cup-:
   H^{q-4}(C)(-2)\longrightarrow H^{q-2}(C)(-1)\bigr),
\]
since $G_1=\PP_C(L_0\oplus L_1)$ and $n_0-n_1=h-6\ell$ by~\eqref{eq:normal}.

We compute its dimension summed over $q$. From
Lemma~\ref{lem:ci22-hodge} and Lefschetz decomposition,
as a graded $\QQ[h,\ell]$-module we have
\[
 H^*(C)=
 \frac{\QQ[h,\ell]}{(h^7,\ell^5)}
 \ \oplus\ \bigoplus_{i=1}^9 p_i\frac{\QQ[\ell]}{(\ell^5)},
\]
where the $p_i$ form a basis of primitive degree six and $hp_i=0$.
For any nonzero rational $\alpha,\beta$, multiplication by
$\alpha h+\beta\ell$ on the first summand has kernel dimension five.
Indeed its cokernel is the quotient by $\alpha h+\beta\ell$,
isomorphic to $\QQ[\ell]/(\ell^5)$, and the ungraded source and target
have equal dimension. Each other summand contributes the line
spanned by $p_i\ell^4$. Thus the total is $5+9=14$.
The two endpoints have multiplicity product $1\cdot4$, and depth
one is the only possible odd depth. Hence $R_-(f_1)=56$.

On $Y_2$ denote the vertices in order by
$A=E_0^{(2)}, B'=G_2, D=G_1^{(2)}, F'=E_1^{(2)}$.
At the second center, the section of $G_1$ lying in the transform of
$E_0$ is $\PP_C(L_1)$. The normal bundle of $G_1$ in $Y_1$ is its
tautological line, which restricts to $L_1$ there. Since the total
transform of $E_0$ is $E_0^{(1)}+G_1$, the two normal classes at this
center are $n_0-n_1$ and $n_1$. Thus the operators for omitted
$B'$ and $D$ are respectively
\[
 n_0-2n_1=2h-7\ell,\qquad n_0-n_1=h-6\ell .
\]
Omitting either one between selected neighbors gives dimension
$14$ as above. Omitting both between selected endpoints gives the
joint kernel of $h$ and $\ell$, since the two forms are independent.
It has basis $h^6\ell^4,p_1\ell^4,\ldots,p_9\ell^4$.

A free parameter can only cross a nonempty block of omitted interior
vertices flanked by selected vertices. The table lists all nonzero contributions, with juxtaposition denoting
a subset. The discrepancies in chain order are $(1,8,6,4)$.
\[
 \begin{array}{lrrrrr}
 \toprule
 S& AF'&AD&B'F'&ADF'&AB'F'\\
 \midrule
 \prod_{i\in S}a_i &4&6&32&24&32\\
 \odd(U_S)&10&14&14&14&14\\
 \bottomrule
 \end{array}
\]
By~\eqref{eq:rank} the total is $4\cdot10+(6+32+24+32)\cdot14=1356$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:change}]
It remains to prove the weighted lower bound. Let
$\psi_N:Y_N\to Y_1$ be the composite blowdown, $N\ge2$. Every center
after the first lies over $E_0^{(1)}$. Thus the reduced inverse image
of $E_0^{(1)}\cup E_1^{(1)}$ consists of the two endpoints and
$G_2,\ldots,G_N$ on the final model. Indeed each new divisor belongs
to this inverse image, whereas the generic point of $G_1$ lies outside
it. Deleting exactly these components gives an open set isomorphic
via $\psi_N$ to $Y_1\setminus(E_0^{(1)}\cup E_1^{(1)})$, whose
$\odd$ is $14$ by Proposition~\ref{prop:jumps}.
Keeping this one nonnegative term in~\eqref{eq:rank} gives
\[
 R_-(f_N)\ \ge\ 1\cdot4\cdot14\prod_{j=2}^N(4+2j).
\]
Together with Lemma~\ref{lem:top} and Proposition~\ref{prop:jumps}
this proves the theorem.
\end{proof}

\section*{Disclosure of AI use}
AI helped develop and check the arguments, draft the manuscript, and write and run verification code.

\end{document}